\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm}
\usepackage[top=25mm,bottom=25mm,left=26mm,right=26mm,headheight=15pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153047}
\definecolor{accent}{HTML}{0A6058}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={A torus period for Brunault's level-seven Mahler measure},
 pdfauthor={Huimin Zheng},
 pdfkeywords={Mahler measure, K3 surfaces, regulators, modular forms, special L-values}]{hyperref}
\allowdisplaybreaks[2]
\title{\color{ink}\bfseries A torus period for Brunault's\\level-seven Mahler measure}
\author{Huimin Zheng}
\date{12 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Brunault's conjectural evaluation of the logarithmic Mahler
measure of $(1+x)(1+y)(1+z)+t$ in terms of $\zeta(3)$ and the value
at $4$ of the $L$-function of $\eta(\tau)^3\eta(7\tau)^3$.
On the associated K3 surface we express the boundary sphere of the
Deninger chain as a rational linear combination of a difference of
two tori and a projected rational curve. Pairing with a closed
dilogarithmic form gives a single binomial series. A harmonic sum
identity of Wei and Xu and a modular parametrization of Sun and Zhou
reduce its evaluation to the radial and angular parts of two CM lattice
sums. The proof determines both coefficients unconditionally.
\end{abstract}

\section*{Introduction}
For a nonzero Laurent polynomial $P$ in $n$ variables let
\[
 m(P)=\int_{[0,1]^n}\log\big|P(e^{2\pi i t_1},\ldots,e^{2\pi i t_n})\big|
 \,dt_1\cdots dt_n .
\]
Set $q_w=e^{2\pi i w}$ and $f_7(w)=\eta(w)^3\eta(7w)^3$, with $\eta$
the Dedekind eta function. We write $L_4=L(f_7,4)$ in the classical
normalization $L(\sum_{n\ge1}a_n q_w^n,s)=\sum_{n\ge1}a_n n^{-s}$.

\medskip\noindent\textbf{Theorem (Brunault's conjecture).}
For the four-variable polynomial proposed in \cite[p.~2]{B} we have
\begin{equation*}
 M:=m\big((1+x)(1+y)(1+z)+t\big)
 =\frac{12}{7\pi^2}\zeta(3)+\frac{441\sqrt 7}{8\pi^5}L_4.
 \tag{1}
\end{equation*}
Equivalently, $M=-\tfrac{48}{7}\zeta'(-2)-6L'(f_7,-1)$.
Indeed, $\zeta'(-2)=-\zeta(3)/(4\pi^2)$, and
$f_7(i/(7y))=7^{3/2}y^3 f_7(iy)$ gives the functional equation
$\Lambda(s)=\Lambda(3-s)$ for
$\Lambda(s)=(\sqrt7/(2\pi))^s\Gamma(s)L(f_7,s)$.

Brunault proved the three-variable formula for $(1+x)(1+y)+z$
in \cite[Theorem~3]{B}. In four variables, Trieu
\cite[\S3.2, especially (3.2.7)]{T} identified the relevant K3 surface
and obtained a rational linear combination of $L'(f_7,-1)$ and
$\zeta'(-2)$ under conjectures of Goncharov and Beilinson.
Our approach uses an explicit calculation in ordinary homology.
\par\medskip
\noindent{\footnotesize\textit{AI disclosure.} The proofs and text were primarily
generated by AI. The scope of human checking is described at the end.}
\clearpage

\subsection*{Outline of the proof}
Put
\[
 b_k=\frac{\binom{2k}{k}^3}{4096^k},\qquad
 S=\sum_{k=0}^{\infty}\frac{b_k}{(2k+1)^2}.
\]
The two parts of the argument give the identities
\begin{align}
 M&=\frac{3\zeta(3)}{\pi^2}+\frac{3S}{4\pi},\tag{2}\\
 S&=-\frac{12\zeta(3)}{7\pi}+\frac{147\sqrt{7}}{2\pi^4}L_4.\tag{3}
\end{align}
In particular, the rational curve accounts for the first term of (2),
but the torus also contributes to the coefficient of $\zeta(3)$ in (1).

The idea of evaluating regulator periods on vanishing tori occurs in
Doran and Kerr \cite[\S4.1]{DK} and Asakura \cite[Theorem~3.2]{A}.
Brunault and Neururer \cite[\S8]{BN} compare Deninger and Shokurov
cycles on elliptic modular surfaces. Here the geometric step is to find
three specific classes in a two-dimensional space. We compute all
coefficients of their relation by transverse intersections. One class
is represented by a curve meeting the deleted divisor. We close its
projection by small cylinders in the open surface, which permits us to
integrate the same smooth closed form over all three classes.
The Fourier modes on the two tori then select precisely the series $S$.

The arithmetic step uses the theorem of Wei and Xu \cite{WX} in which
$S$ occurs together with a weighted harmonic sum. The modular
parametrizations of Sun and Zhou \cite{SZ} allow us to evaluate this
sum separately. Their special combination at discriminant $-7$ cancels
an angular term. For the combination required here this term survives
and gives $L_4$. We spell out this distinction after (16). Related
lattice evaluations for three-variable Mahler measures appear in
Samart \cite{S} and Fei \cite{F}.

\section{A homology relation on the surface}

\subsection{The sign component}

Put $(x_1,x_2,x_3)=(x,y,z)$ and let
\[
 \phi=\prod_{j=1}^3\frac{(1+x_j)^2}{x_j},
 \qquad U=\{\phi=1\}\subset(\mathbb C^\times)^3.
\]
Write $X$ for the minimal resolution of the closure of $U$ in
$(\mathbb P^1)^3$. A critical point of $\phi$ on $U$ would have
$x_j=1$ for all $j$, which is impossible. The boundary of the closure
consists of the twelve lines obtained by setting one coordinate equal
to $-1$ and another equal to $0$ or $\infty$. Up to inversions and
permutations, the only singularity is at $(-1,0,0)$. Indeed, the equation
\[
 xyz-(1+x)^2(1+y)^2(1+z)^2=0
\]
has quadratic part $-yz-(1+x)^2$ there. Thus the twelve singularities
are ordinary double points, each resolved by one blow-up. Adjunction
and the ideal sheaf sequence with ideal $\mathcal O(-2,-2,-2)$ give
trivial dualizing sheaf, connectedness and $h^1(\mathcal O)=0$.
Resolving the rational double points preserves these properties, so
$X$ is a K3 surface.

The change of variables $v_j=(1-x_j)/(1+x_j)$ exhibits $U$ as
$\prod_{j=1}^3(1-v_j^2)=64$. Coordinate inversion becomes a change of
sign. The rank in (4) below also follows from Asakura
\cite[Corollary~3.6 and Theorem~3.8]{A}. His Example~6.11 considers a
Ross symbol at this parameter and the value $L'(f_7,0)$. We give a
direct argument which also identifies the map needed for the pairing.

Use rational coefficients for homology and cohomology unless specified
otherwise. Let $G$ be the group of eight coordinate inversions,
$\chi(g)=(-1)^{\#\text{ inversions in }g}$, and put
$e=\frac18\sum_{g\in G}\chi(g)g$. Let $\kappa$ denote complex conjugation.
We claim that inclusion induces
\[
 eH_2(U)\xrightarrow{\ \sim\ }eH_2(X),
 \qquad \dim eH_2(X)=3. \tag{4}
\]

To verify the first assertion, let $Z=X\setminus U$. Each strict
boundary line meets two exceptional conics and one other strict line,
the latter at the point where its free coordinate equals $-1$.
At such a point the two lines are transverse, as one sees by solving
for the coordinate equal to $0$ after inversion if necessary.
Each exceptional conic meets the strict lines in the two directions
$u=0$ of the tangent cone $u^2+yz=0$, where $u=1+x$.
There are no triple crossings. Inverting the coordinate fixed at $-1$
fixes the corresponding line pointwise. On the exceptional conic this
inversion acts by $[u:y:z]\mapsto[-u:y:z]$, fixing the two marked
points individually. Thus each component has a stabilizer of character
$-1$ acting trivially on its cohomology. At each crossing such an
element preserves \emph{both} branches individually, so it acts trivially
on the difference of the two branch values in the normalization sequence.
It follows from that sequence that $eH^*(Z)=0$. Hence
$eH_c^*(U)\simeq eH^*(X)$, which gives the homology assertion by
Poincar\'e duality.

The finite quotient by $G$ is given by $t_j=2+x_j+x_j^{-1}$ and
$t_1t_2t_3=1$. Away from $t_j=4$ the sign part of the direct image of
the constant sheaf is a local system of rank one. Along each branch
its stalk vanishes, since the corresponding inversion fixes the fibre
pointwise. The complement of the branches is $(\mathbb C^\times)^2$
with the three curves $t_1=4$, $t_2=4$, $t_1t_2=1/4$ removed.
Each is a copy of $\mathbb C^\times$, with three pairwise intersections
in all and no triple intersection. The compactly supported Euler
characteristic of the complement is therefore $3$ and is unchanged
by a rank-one local system, as follows by a cell decomposition.
Only degree two contributes to $eH^*(X)$, proving (4).

The residue of
\[
 \frac{(dx/x)\wedge(dy/y)\wedge(dz/z)}{\phi-1}
\]
extends to a nonzero holomorphic two-form by adjunction and crepancy.
It transforms by $\chi$, and its real part gives a nonzero
$\kappa$-even real cohomology class. Thus the $\kappa$-odd subspace
of $eH_2(X)$ has dimension at most two.

\subsection{The sphere, the tori and the rational curve}

In the cube $-\pi<\alpha_j<\pi$, set
\[
 H=\sum_j\log(2\cos(\alpha_j/2)),\qquad K=\{H\geq0\}.
\]
Strict concavity of $H$ and its unique maximum at the origin show that
$K$ is a compact strictly convex body with smooth boundary. Under
$x_j=e^{i\alpha_j}$ its boundary $\Sigma$ lies in $U$. Orient it by the
outward-normal-first convention in the order $\alpha_1,\alpha_2,\alpha_3$.
It transforms by $\chi$ and is $\kappa$-odd. Being fixed by conjugation
followed by simultaneous inversion, it is a totally real sphere.
The complex structure identifies its tangent bundle with the normal
bundle with reversed orientation, so $\Sigma^2=-2$.

For $|u|<2$, let $h(u)=-\exp(-2i\arcsin(u/2))$ with the branch of
$\arcsin$ vanishing at zero. Then
\[
 \frac{(1+h(u))^2}{h(u)}=u^2,\qquad
 h(-u)=h(u)^{-1},\qquad \overline{h(u)}=h(-\bar u).
\]
The derivative is nonzero. The only possible distinct preimage of
$h(u)$ is $-u$, which would force $h(u)=\pm1$ and hence $u=0$ or
$u=\pm2$. Thus $h$ is injective on the disk. Define
\[
 T_\pm=\{x_j=h(u_j),\ |u_j|=1,\ u_1u_2u_3=\pm1\},
 \qquad u_j=e^{i\theta_j},
\]
oriented by $d\theta_1\wedge d\theta_2$. These tori are disjoint.
Changing the radii to $(r,1,r^{-1})$ for $r$ near $1$ gives disjoint
push-offs, so both self-intersections vanish. Each coordinate inversion
exchanges the tori and preserves the parameter orientation. Conjugation
also exchanges them, reversing both independent angles. Consequently
\[
 T=e[T_+]=\tfrac12([T_+]-[T_-]),\qquad T^2=0,\qquad \kappa T=-T.
\]

At the intersections with $\Sigma$ one has $u_j=\epsilon_j=\pm1$,
since $|h(u_j)|=1$ forces $u_j$ real. Write $\omega=e^{2\pi i/3}$.
Then $x_j=\omega^{\epsilon_j}$. In holomorphic coordinates
$(\log x,\log y)$ the orientation of $\Sigma$ relative to
$(\alpha_1,\alpha_2)$ has sign $\epsilon_3$, since
$H_{\alpha_3}=-\epsilon_3\sqrt3/2$ and the outward normal decreases $H$.
As $d\log h/du=-2i/\sqrt{4-u^2}$, the torus derivatives in these
coordinates are real and diagonal with entries $2\epsilon_j/\sqrt3$
for $j=1,2$. The complex orientation
interleaves real and imaginary parts, so the local intersection sign
is $-\epsilon_1\epsilon_2\epsilon_3$. Each torus has four intersections.
Thus $\Sigma\cdot T_+=-4$, $\Sigma\cdot T_-=4$ and $\Sigma\cdot T=-4$.
The Gram determinant of $\Sigma,T$ is $-16$, so they span the odd
subspace just described.

Let $C$ be the strict transform of the rational curve
\[
 (x,y,z)=(s,-1-s,-(1+s)/s),\qquad D=e[C].
\]
Substitution gives $\phi=1$, and $\kappa D=-D$ by the complex
orientation of $C$. Since $e$ is self-adjoint, we can intersect
$\Sigma,T$ with $C$ itself. The points of $\Sigma\cap C$ are
$(\omega,\omega^2,\omega)$ and its conjugate. Near each, projection
to $x,y$ is unramified and $g=1+x+y$ is a local equation of $C$.
The normal Jacobian in angular coordinates is
$\operatorname{Im}(\overline{ix}\,iy)$, positive at both points after
multiplication by $\epsilon_3$. On either torus the equations
$|1+x|^2=|x|$ and $|1+y|^2=|y|$ give $|y|^2=|x|$ and $|x|^2=|y|$ on
$C$, hence $|x|=|y|=1$. The unique $T_+$ intersection has signs
$(-,+,-)$, and its normal Jacobian is
$\frac43\operatorname{Im}(-\bar x y)>0$. At the conjugate $T_-$ point
the sign is negative. All these intersections are transverse. We obtain
$\Sigma\cdot D=2$ and $T\cdot D=1$. Solving in the basis $\Sigma,T$
gives
\[
 \Sigma+\tfrac32 T=-4D. \tag{5}
\]

\section{Pairing with a smooth closed two-form}

\subsection{The differential identity}

We retain $U$ and $D$ from Section~1 until the end of this section.
Write $\ell_a=\log|a|$, $L_a=d\ell_a$ and $A_a=d\arg a$. For the
Bloch--Wigner dilogarithm $B$ we use
$dB(a)=\ell_a A_{1-a}-\ell_{1-a}A_a$. With the sign convention below,
we use the following real version of the weight-four regulator form
\cite{G}, as in Lal\'in \cite[\S5, (43)--(46)]{L}
\[
 \begin{aligned}
 \Theta(a)&=\ell_{1-a}L_a-\ell_a L_{1-a},\\
 r(a,g,h)&=B(a)\bigl(A_g\wedge A_h-\tfrac13 L_g\wedge L_h\bigr)
       -\tfrac13\Theta(a)\wedge(\ell_g A_h-\ell_h A_g),\\
 R&=-\sum_{\mathrm{cyc}}r(-x,y,z).
 \end{aligned}
\]
It is smooth on $U$ and transforms by $\chi$, since $B(1/a)=-B(a)$
and $\Theta(1/a)=-\Theta(a)$.

For a direct check of closedness, suppress wedge signs and put
\[
 J(a,b,c)=A_a A_b A_c
 -\tfrac13(A_a L_b L_c+L_a A_b L_c+L_a L_b A_c).
\]
For $b=1-a$ the identity $d\log a\wedge d\log b=0$ gives
$A_a A_b=L_a L_b$ and $L_a A_b+A_a L_b=0$, so
$J(a,b,h)=\tfrac23L_a L_b A_h$. Using $d\Theta(a)=-2L_a L_b$ gives
\[
 dr(a,g,h)=\ell_a J(b,g,h)-\ell_b J(a,g,h)
             +\ell_g J(a,b,h)-\ell_h J(a,b,g).
\]
The expression on the right is alternating and multiplicatively
additive in the four slots, with constants of modulus one contributing
zero. In the cyclic sum the first three slots may therefore be taken
as $x,y,z$ and the last as $(1+x)(1+y)(1+z)$. Its square is $xyz$
on $U$, proving $dR=0$.

\subsection{Closing the curve in the open surface}

By (4), $R$ pairs with $D$ via its unique lift in $eH_2(U)$.
We show that the pairing equals the ordinary improper integral on $C$.
The missing parameters $s=0,-1,\infty$ map to nodes. At each, permute
and invert coordinates to put the node at $(-1,0,0)$. In the blow-up
chart
\[
 t=\frac{1+x}{1-x},\qquad v=y/t,\qquad w=z/t
\]
the surface equation is
$(t^2-1)vw=4(1+tv)^2(1+tw)^2$, so the exceptional equation is $vw=-4$.
Thus $w$ is holomorphic in $t,v$
near any compact annulus in $v\in\mathbb C^\times$ for $|t|$ sufficiently
small. For clarity, the transformed triples at $s=0,-1,\infty$,
respectively, may be taken to be
\[
 (-1-s,s,-s/(1+s)),\quad(s,-1-s,-(1+s)/s),\quad
 (-(1+s)/s,1/s,-1/(1+s)).
\]
In all three cases $t$ is a local parameter and the strict transform
has the form $v=v_0(t)$ with $v_0(0)=-2$. Inversion $j$ of $x$ sends $(t,v)$ to $(-t,-v)$.
Truncate at $|t|=\delta$, writing $\gamma$ for the oriented boundary
of the truncated curve at this end. Use the cylinder $H_\delta$ given by
\[
 |t_0|=\delta,\quad
 (t,v)=(e^{i\pi s'}t_0,e^{i\pi s'}v_0(t_0)),\qquad 0\le s'\le1,
\]
oriented so that $\partial H_\delta=j\gamma-\gamma$. As $ej=-e$,
the chain $e(C_{\mathrm{trim}}+\frac12\sum H_\delta)$ is closed in $U$.
If $K_0$ denotes the removed disk with $\partial K_0=-\gamma$, then
$\frac12(H_\delta-K_0+jK_0)$ is a cycle in a disk times an annulus,
whose second homology vanishes. Projecting by $e$ at each end proves
that the closed chain represents $D$ in $X$.

On this collar, for each argument $a=-x_j$ either $a$ or $1-a$ is
$t$ times a holomorphic unit. In the cylinder parameters the expansions
at zero and $B(1-a)=-B(a)$ give
$B(a),\Theta(a)=O(\delta(1+|\log\delta|))$, the latter estimate
coefficientwise. The pulled-back $L,A$ are bounded, and the logarithms
are $O(1+|\log\delta|)$. Hence the integral over each cylinder is
$O(\delta(1+|\log\delta|)^2)$. On the punctured disk the same estimates
hold with $|t|$ in place of $\delta$ in the coframe
$d\log|t|,d\arg t$, giving absolute integrability. The coordinate
changes affect $R$ at most by a sign. This proves the asserted pairing.

\subsection{The three integrals}

The same formula defines $R$ on the unit torus away from coordinates
equal to $-1$. There $dB(-x)=-\log|1+x|\,d\alpha_1$ and similarly
for $y,z$, so $dR=H\,d\alpha_1\wedge d\alpha_2\wedge d\alpha_3$.
Stokes on $K$ and Jensen's formula in $t$ give
\[
 \int_\Sigma R=(2\pi)^3 M. \tag{6}
\]

On $C$ put $a=-s$, $b=1-a$, $c=1-1/a=-b/a$. The three arguments
$-x,-y,-z$ are $a,b,c$. Modulo constants of modulus one, the exterior
products $b\wedge c,c\wedge a,a\wedge b$ have signs $+,-,+$ relative
to $a\wedge b$. The functions $B$ and forms $\Theta$ have the same
signs under the substitutions $a,b,c$. By bilinearity in the last two
slots the three terms therefore equal $r(a,a,1-a)$ pointwise.
Write $u=\ell_a$, $v=\ell_{1-a}$, $\theta=v\,du-u\,dv$. Then
\[
 r(a,a,1-a)=\tfrac23 B(a)\,du\wedge dv-\tfrac13\theta\wedge dB(a).
\]
Since $d\theta=-2\,du\wedge dv$ and the boundary integrals of $B\theta$
tend to zero at $0,1,\infty$, integration by parts gives
$\int r(a,a,1-a)=\frac43\int B(a)\,du\wedge dv$.
For $a=p e^{i\beta}$, $0<p<1$, the $n$th sine coefficients of $B(a)$
and of $du\wedge dv$ relative to $dp\wedge d\beta$ are respectively
$p^n(n^{-2}-n^{-1}\log p)$ and $p^{n-1}$. Orthogonality and radial
integration give $\pi\sum_{n\ge1}3/(4n^3)$ on the disk, with
nonnegative terms after angular integration. Inversion preserves
$B(a)\,du\wedge dv$ and supplies an equal integral outside. Thus
\[
 \int_D R=-6\pi\zeta(3). \tag{7}
\]

Finally, $\int_T R=\int_{T_+}R$ by the character of $R$. On $T_+$,
$|1+x|^2=|x|$ gives $\Theta(-x)=0$, and $(1+x)^2/x=u_1^2$ gives
$dB(-x)=\ell_x\,d\theta_1$. For $m=2n+1$ put
$a_m=\binom{2n}{n}/(16^n m)$. Expanding
$\log(-h(u))=-2i\arcsin(u/2)$ yields, with sums over positive odd $m$,
\[
 \begin{aligned}
 \ell_x&=\sum_m a_m\sin(m\theta_1),&
 A_x&=\sum_m m a_m\sin(m\theta_1)\,d\theta_1,\\
 B(-x)&=-\sum_m \frac{a_m}{m}\cos(m\theta_1),&
 L_x&=\sum_m m a_m\cos(m\theta_1)\,d\theta_1.
 \end{aligned}
\]
The integration constant vanishes at $u_1=i$, where $-x$ is real.
All series converge absolutely with their derivatives. Since
$\theta_3=-\theta_1-\theta_2$ modulo $2\pi$, the cyclic area forms
coincide and only equal frequencies in the three factors survive
averaging. At a common frequency the averages of
$\cos(m\theta_1)\sin(m\theta_2)\sin(m\theta_3)$ and
$\prod_j\cos(m\theta_j)$ are $-1/4$ and $1/4$, respectively.
Each cyclic term $r$ has mean coefficient $\frac13\sum_m m a_m^3$.
As $\sum_m m a_m^3=S$, we find
\[
 \int_T R=-4\pi^2 S. \tag{8}
\]
In particular (5) gives
$8\pi^3 M-6\pi^2 S=24\pi\zeta(3)$, proving (2).

\section{Evaluation of the binomial series}

\subsection{A harmonic sum}

Write \(G_0=L(\chi_{-4},2)\) for Catalan's constant. Set
\[
 h_k=\sum_{j=1}^k\frac{1}{j^3},\qquad
 o_k=h_{2k}-\frac18 h_k,\qquad
 W=\sum_{k\geq 0}(42k+5)b_k(17h_{2k}-2h_k),
\]
where \(h_0=0\). Theorem~1.4, equation~(1.9), of Wei and Xu
\cite{WX} gives
\[
 W-27S=\frac{240}{\pi}\zeta(3)-128G_0. \tag{9}
\]
Indeed, \((1/2)_k/k!=4^{-k}\binom{2k}{k}\), so the summation weight
in that theorem is precisely \(b_k\). We evaluate \(W\) by passing
from a modular parametrization to two lattice sums of different weights.

\subsection{The modular parametrization and the Ramanujan weight}

In this section $B,D,U,V$ denote modular arguments or functions,
independently of the geometric notation above. Let $q=q_z$. Initially take \(z\) high on
the positive imaginary axis. With the usual Jacobi theta constants put
\[
 \lambda=\lambda(2z)=\frac{\vartheta_2(2z)^4}{\vartheta_3(2z)^4},
 \qquad p=4\lambda(1-\lambda),\qquad c=1-2\lambda,\qquad
 \theta=p\frac{d}{dp},\qquad Q=q\frac{d}{dq}.
\]
We use the branch \(0<\lambda<1/2\). The quadratic transformation of
the Gauss function and Clausen's identity give
\[
 d_k=\left(\frac{(1/2)_k}{k!}\right)^3,\qquad
 F=\sum_{k\geq0} d_k p^k
 ={}_2F_1\left(\tfrac12,\tfrac12\,;1\,;\lambda\right)^2
 =\vartheta_3(2z)^4 .
\]
The differential identity \(Q\lambda=\lambda(1-\lambda)F\) gives
\(Q\log p=cF\). Define
\[
 \begin{aligned}
 A_h&=F^{-1}\sum_{k\geq0}d_k h_k p^k,&
 A_o&=F^{-1}\sum_{k\geq0}d_k o_k p^k,\\
 U(w)&=\sum_{n\geq1}\frac{\sigma_5(n)}{n^3}q_w^n,&
 V(w)&=\sum_{n\geq1}\frac{\sigma_3(n)}{n^3}q_w^n,
 \end{aligned}
\]
where \(\sigma_j(n)=\sum_{d\mid n}d^j\). Write \(B=z+1/2\) and
\(D=2z\). The identities of Sun and Zhou \cite[Theorem~1.2(a),
(1.34)--(1.35)]{SZ} take the form
\[
 \begin{aligned}
 A_h&=8\bigl[U(B)-8U(D)\bigr]+4\bigl[4V(z)-V(4z)\bigr],\\
 A_o&=U(D)-8U(B).
 \end{aligned} \tag{10}
\]

Here is a direct derivation fixing the normalizations before
differentiation. For \(\mathcal L=\theta^3-p(\theta+1/2)^3\), the
coefficient recurrence \(k^3d_k=(k-1/2)^3d_{k-1}\) gives
\[
 \mathcal L F=0,\qquad
 \mathcal L(FA_h)=F-1,\qquad \mathcal L(FA_o)=pF/8,
\]
the last equality using \(o_k-o_{k-1}=(2k-1)^{-3}\).
The equation \(\mathcal L f=0\) is the symmetric square of
\(\bigl[\theta^2-p(\theta+1/4)^2\bigr]g=0\), as follows by
differentiating products of solutions. Under the quadratic
transformation a basis for the latter equation is given by the Gauss
functions with parameters \((1/2,1/2;1)\) and arguments \(\lambda\)
and \(1-\lambda\). Their ratio is proportional to \(z\) by elliptic
inversion. Hence \(F,zF,z^2F\) solve \(\mathcal L f=0\).
In \(\mathcal L(FA)\), expressed as a differential operator in \(Q\)
acting on \(A\), the coefficients of orders zero through two therefore
vanish. The leading coefficient is \(F(1-p)/(cF)^3\), giving
\[
                 \mathcal L(FA)=\frac{Q^3 A}{cF^2}.
\]

For \(E_4(w)=1+240\sum_{n\geq1}\sigma_3(n)q_w^n\) and
\(E_6(w)=1-504\sum_{n\geq1}\sigma_5(n)q_w^n\), we need
\[
 E_6(B)=cF^3(1+8p),\qquad E_6(D)=cF^3(1+p/8),\qquad
 E_4(z)-16E_4(4z)=-15cF^2 .
\]
To verify these, put \(a=\vartheta_2(2z)^2\),
\(b=\vartheta_4(2z)^2\). The duplication and translation formulas give
\(\vartheta_3(B)^2=b+ia\) and \(\vartheta_2(B)^4=4iab\).
Substitution in
\[
 2E_6=(\vartheta_3^4+\vartheta_2^4)
       (\vartheta_3^4+\vartheta_4^4)(\vartheta_4^4-\vartheta_2^4)
\]
gives \(E_6(B)=(b^2-a^2)[(b^2-a^2)^2+36b^2a^2]\).
The same product at \(D\) gives the second identity. The duplication
formulas and \(2E_4=\vartheta_2^8+\vartheta_3^8+\vartheta_4^8\) yield
\[
 E_4(z)=F^2(1+14\lambda+\lambda^2),\qquad
 16E_4(4z)=F^2[1+14(1-\lambda)+(1-\lambda)^2].
\]
Applying \(Q^3\) to the two right-hand sides of (10) now gives
\(cF^2(F-1)\) and \(pcF^3/8\), respectively. Both sides of each
identity have power series in \(q\) with zero constant term. This
proves (10) near the cusp and hence along the stated branch.

We specialize to \(z=iy\), \(y=\sqrt7/2\), taking the derivatives
before specialization. The classical singular value and Ramanujan
series, recalled in \cite[(1.4) and Table~1]{SZ}, are
\[
 \lambda(i\sqrt7)=\frac{8-3\sqrt7}{16},\qquad
 \sum_{k\geq0}(42k+5)b_k=\frac{16}{\pi}.
\]
Here \(p=1/64\), \(c=3\sqrt7/8\) and \(d_kp^k=b_k\).
Since \(\partial_y\log p=-2\pi cF\), the product rule at this point
gives
\[
 (42\theta+5)(FA)
   =\frac{16}{\pi}A-\frac{42}{2\pi c}\partial_y A
   =\frac{16}{\pi}\Delta A,\qquad \Delta=1-y\partial_y .
\]
Taking \(A=17A_o+A_h/8\) in (10) thus yields
\[
 W=\frac{16}{\pi}\Delta
 \left[9U(D)-135U(B)+2V(z)-\tfrac12 V(4z)\right]. \tag{11}
\]

\subsection{Poisson summation and the constant terms}

For \(w=X+iY\) put
\[
 \begin{aligned}
 S_j(w)&=Y^j\sum_{m,n}' |mw+n|^{-2j},\\
 T_3(w)&=\frac{Y}{3}\partial_Y S_3(w)
       =Y^3\sum_{m,n}'\frac{\operatorname{Re}((mw+n)^2)}{|mw+n|^8},
 & P(w)&=2S_3(w)+3T_3(w).
 \end{aligned}
\]
The prime omits \((0,0)\), and \(X\) is held fixed. At the arguments
in (11), \(X\) is zero or one half, and \(\Delta\) acts on each term
as \(1-Y\partial_Y\). With \(v_l=2\pi lY\), Poisson summation in \(n\)
gives
\[
 \begin{aligned}
 S_2(w)&=2\zeta(4)Y^2+\frac{\pi\zeta(3)}Y
                          +\frac{2\pi}Y\Delta V(w),\\
 S_3(w)&=2\zeta(6)Y^3+\frac{3\pi\zeta(5)}{4Y^2}
   +\frac{\pi}{2Y^2}\sum_{l\geq1}\sigma_{-5}(l)
               (3+3v_l+v_l^2)q_w^l .
 \end{aligned}
\]
Indeed, at frequency \(k\) the Fourier transforms of
\((x^2+h^2)^{-2}\) and \((x^2+h^2)^{-3}\), for \(h>0\),
are \(\pi e^{-v}(1+v)/(2h^3)\) and
\(\pi e^{-v}(3+3v+v^2)/(8h^5)\), with \(v=2\pi |k|h\).
These follow by differentiating the transform for exponent one.
The two signs of \(k\) have equal phases here. Applying
\(2+Y\partial_Y\) to \(S_3\) removes the entire \(\zeta(5)\) term
and replaces the polynomial in the sum by \(-v_l^2(1+v_l)\).
We obtain
\[
 \begin{aligned}
 \Delta U(w)&=\frac{5\zeta(6)Y^3}{\pi^3}-\frac{P(w)}{2\pi^3},\\
 \Delta V(w)&=\frac{Y S_2(w)}{2\pi}-\frac{\zeta(4)Y^3}{\pi}
                              -\frac{\zeta(3)}2 .
 \end{aligned} \tag{12}
\]
All series differentiated here converge locally normally. For the
Epstein expansions compare Zhou \cite[Theorem~1.1(a)]{Z}.

\subsection{The CM lattices}

Write \(d=i\sqrt7\), so \(B=(1+d)/2\), \(D=d\), \(z=d/2\).
Let \(\mathcal O=\mathbb Z[B]\) be the maximal order,
\(\mathcal O'=\mathbb Z[d]\), and \(N\) the norm.
The class number is one by the Minkowski bound \(2\sqrt7/\pi<2\),
and the units are \(\pm1\). If \(a,b\) are odd then
\((a+bd)/2\) has even norm. Thus all elements of odd norm belong to
\(\mathcal O'\). In fact \(\mathcal O'\) is the disjoint union of
\(2\mathcal O\) and the odd-norm elements of \(\mathcal O\), by the
parity of the two coefficients in \(\mathbb Z[d]\).

Rescaling the rectangular lattices gives
\[
 \begin{aligned}
 S_2(z)-S_2(4z)
 &=16y^2\sum_{m,n}'\frac{\mathbf 1_{2\mid n}-\mathbf 1_{2\mid m}}
                              {(n^2+7m^2)^2}\\
 &=-16y^2\sum_{\substack{\alpha\in\mathcal O\\N(\alpha)\ \mathrm{odd}}}
                  \frac{\chi_{-4}(N(\alpha))}{N(\alpha)^2}\\
 &=-32y^2G_0L(\chi_{28},2)=-\frac{16\pi^2}{\sqrt7}G_0 .
 \end{aligned} \tag{13}
\]
The sign follows by reducing \(n^2+7m^2\) modulo four when \(n,m\)
have opposite parity. For the third equality, twist the ideal-counting
convolution \(1*\chi_{-7}\) by \(\chi_{-4}\) and count both generators.
Here \(\chi_D\) denotes the Kronecker character of discriminant \(D\).
The Bernoulli polynomial sums
\[
 \sum_{a=1}^{28}\chi_{28}(a)B_2(a/28)=\frac47,\qquad
 \sum_{a=1}^{7}\chi_{-7}(a)B_3(a/7)=\frac{48}{343}
\]
and the Fourier expansions of \(B_2,B_3\), with quadratic Gauss sums
\(\sqrt{28}\) and \(i\sqrt7\), give
\[
 L(\chi_{28},2)=\frac{2\pi^2}{7\sqrt7},\qquad
 L(\chi_{-7},3)=\frac{32\pi^3}{343\sqrt7}. \tag{14}
\]

Jacobi's cube identity gives
\[
 f_7(w)=\frac12\sum_{\alpha\in\mathcal O}\alpha^2 q_w^{N(\alpha)}.
 \tag{15}
\]
To check the normalization, expand the eta product as
\[
 \frac14\sum_{a,b\ \mathrm{odd}}\chi_{-4}(a)\chi_{-4}(b)\,ab\,
                        q_w^{(a^2+7b^2)/8}.
\]
The numbers \(\beta=(a+bd)/2\) in this sum are exactly the elements
divisible by just one of the two primes \(B,\bar B\) above \(2\).
The character product is \(+1\) precisely when \(B\mid\beta\), as is
seen from \(\beta=(a-b)/2+bB\). Pair conjugate terms and use
\(\beta^2-\bar\beta^2=abd\). Writing \(\beta=B\alpha\) in the half
with positive character product gives
\[
 \frac{1}{2d}\sum_{\substack{\alpha\in\mathcal O\\\bar B\nmid\alpha}}
 (B^2\alpha^2-\bar B^2\bar\alpha^2)q_w^{N(\alpha)} .
\]
The omitted multiples \(\bar B\gamma\) can be inserted since their
numerators \(4(\gamma^2-\bar\gamma^2)\) cancel in conjugate pairs.
Now \(B^2-\bar B^2=d\) proves (15).

Put \(Z=\zeta(3)L(\chi_{-7},3)\). The full lattice gives
\(S_3(B)=2y^3Z\) and \(T_3(B)=2y^3L_4\).
For \(\mathcal O'\), the sublattice \(2\mathcal O\) contributes
\(1/64\) of each unscaled lattice sum. The odd-norm contribution has
factor \((1-1/8)^2=49/64\) in the radial sum. For the angular sum use
\(\alpha^2/N(\alpha)^4\) before taking real parts. Excluding multiples
of \(B\) and \(\bar B\) by inclusion and exclusion gives the factor
\[
 (1-B^2/16)(1-\bar B^2/16)=77/64,
\]
since \(B^2+\bar B^2=-3\). Restoring the scale
\((\operatorname{Im}D/y)^3=8\) yields
\[
 S_3(D)=\tfrac{25}{4}S_3(B),\qquad T_3(D)=\tfrac{39}{4}T_3(B).
\]
The angular factor also follows from the oldform identity in
Fei \cite[Propositions 3.22 and 3.24]{F}, since
$2^3(1+3/2^4+8/4^4)=39/4$. Consequently
\[
 15P(B)-P(D)=2y^3\left(\tfrac{35}{2}Z+\tfrac{63}{4}L_4\right).
 \tag{16}
\]

\subsection{Cancellation of the auxiliary terms}

In (11)--(12) the cubic term in \(y\) cancels because
\(-315\zeta(6)/\pi^3+30\zeta(4)/\pi=0\). By (13) the \(S_2\)
contribution inside the bracket is
\(y[S_2(z)-S_2(4z)]/\pi=-8\pi G_0\). Hence
\[
 W=\frac{72}{\pi^4}[15P(B)-P(D)]-128G_0-\frac{12}{\pi}\zeta(3).
\]
Comparing with (9) eliminates \(G_0\) and gives
\[
 S=\frac{8}{3\pi^4}[15P(B)-P(D)]-\frac{28}{3\pi}\zeta(3).
\]
Substitution of (14), (16), and \(y^3=7\sqrt7/8\) proves (3).
Combining (2) and (3) proves (1). \hfill$\square$

\paragraph{Comparison with the harmonic sum of Sun and Zhou.}
To see why the value $L_4$ appears here, replace the harmonic factor in
$W$ by $h_{2k}-r h_k$. In (10) this amounts to taking
$A_o+(1/8-r)A_h$. The coefficients of $U(B),U(D)$ are then
$-7-8r$ and $-7+64r$. Thus, before the common factors in (11)--(12),
the coefficient of $T_3(B)$ in the corresponding combination of
$T_3(B),T_3(D)$ is
\[
 (-7-8r)+\tfrac{39}{4}(-7+64r)=616r-\tfrac{301}{4}.
\]
It vanishes at $r=43/352$, the parameter in \cite[(1.31)]{SZ}.
This is the cancellation reflected by the combination with coefficients
$39,-4$ in \cite[Proposition~3.3(b), (3.43)]{SZ}.
Equation (9) instead uses $17$ times the sum at $r=2/17$.
The coefficient becomes $-189/4$, accounting for the angular
contribution in (16).

\section{Two deformations and the torus period}

The proof above works at a single parameter. Here are two ways of seeing
the correction term by deformation.

\paragraph{The eight local tori.}
Consider the family $\prod_j(X_j+X_j^{-1})=b$. Squaring $x_j=X_j^2$
maps it to $\phi=b^2$. At $b=0$ the eight triple points have
$X_j=\epsilon_j i$ for $\epsilon_j\in\{1,-1\}$. For $0<b\le1$ set
$u_j=X_j+X_j^{-1}$ and take $|u_j|=b^{1/3}$ with $\prod_j u_j=b$.
The inverse branch
\[
 X_j=\epsilon_j i\exp\bigl(-i\epsilon_j\arcsin(u_j/2)\bigr)
\]
continues on this interval and squares to $h(\epsilon_j u_j)$.
At $b=1$ each local torus therefore maps with degree one to the torus
labelled by $\prod_j\epsilon_j$. The angular orientations agree.
The signed average with weights $(\prod_j\epsilon_j)/8$ maps to $T$.

\paragraph{The endpoint correction in a second family.}
Consider $m((1+x)(1+y)(1+a z)+t)$ for $0\le a\le1$. At $a=0$ this
is the elliptic example proved in \cite[Theorem~3]{B}. Let
$V=|(1+x)(1+y)|$ with independent Haar variables. Write $k(u)$ for
the density of $V/4$ on $(0,1)$. Multiplicative convolution of two
copies of the density $2/(\pi\sqrt{1-u^2})$ gives
\[
 k(u)=\frac4{\pi^2}\int_0^{\pi/2}
 \frac{d\theta}{\sqrt{\cos^2\theta+u^2\sin^2\theta}},
 \qquad k(1/u)=u k(u),
\]
where the integral extends the function to every $u>0$. For $4r>1$
the expectation of $\log^+(rV)$ is
\[
 h_*(r)=\int_1^{4r}\log(4r/u)\, k(u)\frac{du}{u}
\]
by substituting the reciprocal variable. The right side continues
analytically through $4r=1$, whereas the expectation is zero for
$4r\le1$. After Jensen in $t$, take $r=|1+a z|$. Thus the term to
subtract from the average of $h_*$ is supported on $r<1/4$, starting
when $a>3/4$. At $a=1$ the density of $r$ is
$1/(\pi\sqrt{1-r^2/4})$ on $(0,2)$. The correction is
\[
 \begin{aligned}
 C_*&=\int_0^1 k(u)\frac{du}{u}
       \int_0^{u/4}\log\frac{u}{4r}\,\frac{dr}{\pi\sqrt{1-r^2/4}}\\
    &=\frac{S}{4\pi}=-\frac{1}{16\pi^3}\int_T R .
 \end{aligned}
\]
Indeed Tonelli permits expansion of the inner density in powers
$\binom{2n}{n}r^{2n}/(\pi16^n)$. Each log integral gives
$(u/4)^{2n+1}/(2n+1)^2$, and the even moments of $k$ are
$\binom{2n}{n}^2/16^n$. This computation explains the same series in
two different constructions. Neither continuation of an intermediate
regulator class nor a determination of its monodromy is required.

\section*{Use of artificial intelligence}
The author suggested comparing related Mahler measure problems through
deformations and checked and understood parts of the proof.
OpenAI Codex and its subagents developed the main arguments, performed
the calculations and internal checks, searched the literature, and
generated most of the text. The proof has not been checked in full by
a human. No numerical identification is used to establish an equality.


\begin{thebibliography}{99}
\small
\bibitem{A} M.~Asakura, \emph{A generalization of the Ross symbols in
higher $K$-groups and hypergeometric functions I},
\href{https://arxiv.org/abs/2003.10652}{arXiv:2003.10652}.
\bibitem{B} F.~Brunault, \emph{On the Mahler measure of $(1+x)(1+y)+z$},
\href{https://perso.ens-lyon.fr/francois.brunault/recherche/LE3.pdf}{author's manuscript},
p.~2. See also \href{https://arxiv.org/abs/2305.02992}{arXiv:2305.02992}.
\bibitem{BN} F.~Brunault and M.~Neururer, \emph{Mahler measures of
elliptic modular surfaces}, \href{https://arxiv.org/abs/1710.04602}{arXiv:1710.04602}.
\bibitem{DK} C.~F.~Doran and M.~Kerr, \emph{Algebraic $K$-theory of
toric hypersurfaces}, \href{https://arxiv.org/abs/0809.4669}{arXiv:0809.4669}.
\bibitem{F} J.~Fei, \emph{Mahler measure of 3D Landau--Ginzburg potentials},
\href{https://arxiv.org/abs/2009.09701}{arXiv:2009.09701}.
\bibitem{G} A.~B.~Goncharov, \emph{Explicit regulator maps on polylogarithmic
motivic complexes}, \href{https://arxiv.org/abs/math/0003086}{arXiv:math/0003086},
Theorem~2.2 and the weight-four example.
\bibitem{L} M.~N.~Lal\'in, \emph{An algebraic integration for Mahler measure},
\href{https://arxiv.org/abs/math/0609851}{arXiv:math/0609851}.
\bibitem{S} D.~Samart, \emph{Three-variable Mahler measures and special
values of modular and Dirichlet $L$-series},
\href{https://arxiv.org/abs/1205.4803}{arXiv:1205.4803}.
\bibitem{SZ} Z.-W.~Sun and Y.~Zhou, \emph{Series involving central binomial
coefficients and higher-order harmonic numbers},
\href{https://arxiv.org/abs/2602.12091v2}{arXiv:2602.12091v2},
(1.4), (1.34)--(1.35), (1.45) and Table~1.
\bibitem{T} Trieu Thu Ha, \emph{The Mahler measure of exact polynomials and
special $L$-values of $K3$ surfaces},
\href{https://arxiv.org/abs/2412.00893v3}{arXiv:2412.00893v3},
\S3.2, equation (3.2.7).
\bibitem{WX} C.~Wei and C.~Xu, \emph{On two conjectural series involving
Riemann zeta function}, \href{https://arxiv.org/abs/2310.04642}{arXiv:2310.04642},
Theorem~1.4, equation (1.9).
\bibitem{Z} Y.~Zhou, \emph{Ramanujan series for Epstein zeta functions},
\href{https://arxiv.org/abs/1410.8312}{arXiv:1410.8312}.
\end{thebibliography}
\end{document}